\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Ruled quartics and quintics over extensions of the integers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Ruled quartics and quintics over extensions of the integers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct finitely generated domains inside rational function
fields where a single quartic in three unknowns or a single
quintic in four represents any computably enumerable set.
A congruence recovers a unique invertible parameter on the
normalisation. Two coefficients of a local expansion record
an integer computation, while the remaining variables vary
in affine fibres. This gives dense solutions on affirmative
instances, even over number fields with no real embedding.
We prove matching degree bounds for a class of ruled
hypersurfaces, including points without a rational lift.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
showed that polynomial equations over the integers represent
every computably enumerable set. Sun and Xie~\cite{SX}
study the number of ordinary integer unknowns.
Here the coefficients remain integers and the unknowns
range over a fixed extension inside a rational function field.
Only the classical representation theorem is needed.

The curve construction of Theorem~436.5 of~\cite{Full56}
gives a ternary sextic and a quaternary quartic when the
field has a real embedding. On positive instances the
solutions in the ring have one-dimensional closure.
We ask instead for dense solutions on a surface or a threefold,
without an ordering. In three variables the degree decreases
to four. In four variables the degree increases to five.
The price of both bounds is a change of domain from ordinary
integers. In fact every input in our construction fails over
the ring of integers itself.

\begin{restated}{th:ruled80}
There are effective finitely generated rings
\[
 \mathcal O_K\subset A_K\subset B_K\subset K(S)
\]
as in Theorem~436.1 of~\cite{Full56}, defined by the same data for
every number field \(K\) of degree prime to seven. Fix
\(h=1\) or \(2\), and let \(a=h+2\). For every computably
enumerable \(D\subseteq\mathbb N\) one can compute from
an index of \(D\) a single polynomial
\[
              H(e,x,y,v_1,\ldots,v_h)\in\Z[e,x,y,v_1,\ldots,v_h].
\]
For each \(e\in\mathbb N\) its zero set \(Z_e\) has the
following properties.
\begin{enumerate}
\item It is a geometrically integral rational hypersurface
of degree \(a+1\) in the \(a\) unknowns. Its normalisation
over \(\Q\) is \(\mathbb G_m\times\mathbb A^h\).
Over an algebraic closure it admits no nontrivial algebraic
action of the additive group.
\item It has a point over \(B_\Q\) and none over \(\mathcal O_K\).
For every ring \(A_\Q\subseteq R\subseteq A_K\),
\[
                     Z_e(R)\ne\varnothing\iff e\in D .
\]
Every such point is smooth over \(K(S)\). In the affirmative
case already the points over \(A_\Q\) are Zariski dense.
\end{enumerate}
\end{restated}

For instance \(\Q(i)\) has degree two, so the same equations
work on the corresponding rings in \(\Q(i)(S)\).
The point of the moving direction in Figure~\ref{fig:ruled80}
is that even over an algebraic closure the hypersurface cannot
be a product with an affine line. Theorem~\ref{th:bound80}
gives the matching degree bound for the class
\eqref{eq:inc80}, where one coordinate has two poles.
It does not assert a minimum for arbitrary hypersurfaces.

\begin{figure}[ht]
\centering
\begin{tikzcd}[row sep=1.5em,column sep=4em]
 \mathbb G_m\times\mathbb A^h\arrow[d,"U"']\arrow[r,"\mathrm{finite}"]&
 Z_e\arrow[d,"X"]\\
 \mathbb G_m\arrow[r,"{t^2(1+ct)/U}"'] & \mathbb A^1
\end{tikzcd}
\caption{The lower map has degree three. For a general value
of \(X\) the three affine hyperplanes above it intersect.
These intersections constrain every additive action.}
\label{fig:ruled80}
\end{figure}
\section[Ruled equations in three and four unknowns]{Ruled equations in three and four unknowns}
\label{sec:ruled80}

Can one pass from the curves in Theorem~436.1 of~\cite{Full56} to
one equation whose solutions are dense in a surface or a
threefold? Adding a free coordinate leaves a translation
symmetry. Combining equations by sums of squares can restrict
all solutions to a curve and uses an ordering. Here the
directions of the affine fibres vary. Two pieces of information
survive the elimination of the parameter. A congruence recovers
it uniquely, and one coordinate alone reads off the integer
witnesses.

\begin{theorem}\label{th:ruled80}
There are effective finitely generated rings
\[
 \mathcal O_K\subset A_K\subset B_K\subset K(S)
\]
as in Theorem~436.1 of~\cite{Full56}, defined by the same data for
every number field \(K\) of degree prime to seven. Fix
\(h=1\) or \(2\), and let \(a=h+2\). For every computably
enumerable \(D\subseteq\mathbb N\) one can compute from
an index of \(D\) a single polynomial
\[
              H(e,x,y,v_1,\ldots,v_h)\in\Z[e,x,y,v_1,\ldots,v_h].
\]
For each \(e\in\mathbb N\) its zero set \(Z_e\) has the
following properties.
\begin{enumerate}
\item It is a geometrically integral rational hypersurface
of degree \(a+1\) in the \(a\) unknowns. Its normalisation
over \(\Q\) is \(\mathbb G_m\times\mathbb A^h\).
Over an algebraic closure it admits no nontrivial algebraic
action of the additive group.
\item It has a point over \(B_\Q\) and none over \(\mathcal O_K\).
For every ring \(A_\Q\subseteq R\subseteq A_K\),
\[
                     Z_e(R)\ne\varnothing\iff e\in D .
\]
Every such point is smooth over \(K(S)\). In the affirmative
case already the points over \(A_\Q\) are Zariski dense.
\end{enumerate}
\end{theorem}

The degree counts the unknowns after fixing the input.
Thus the degrees are four in three variables and five in
four. Smoothness here concerns the points just specified.
The hypersurfaces themselves can be singular.
The rings are proper extensions of their constant rings,
and \(S\) is transcendental. In particular this construction
gives no affirmative instances over \(\Z\).

\subsection{A fixed ring and a moving hyperplane}

Use \cite[(1254)]{Full56} and \cite[(1255)]{Full56} with
\(r=2,\ N=4,\ p=7,\ q=631\). Choose the universal
quadratic list \(Q_j(\mathbf n)=0\) to represent in its
first slot the set
\[
             \{1+(i+e)^2+i:e\in W_i,\ i,e\in\mathbb N\}.
\]
Here \(W_i\) is the usual enumeration of computably enumerable
sets. Subtracting one and taking the integer square root
recovers \(i+e\). Use the theorem of
Davis--Putnam--Robinson--Matiyasevich~\cite{DPR,Mat},
four squares and gate equations as in the proof of
Theorem~436.1 of~\cite{Full56}. Include the redundant equation
\(n_1=1+\sum_{\ell=1}^4 m_\ell^2\) with fresh integer slots,
so that \(n_1>0\) even on rational solutions. Keep a further
unrestricted slot. These choices are made once.

For clarity, \(T=qS,\ g=5+T^d,\ J=g-2,\ s_i=4^{i-1}\),
and
\[
 f_i=1+2T^{s_i}J+2J^4T^{d_i-4d},\qquad
 B_K=\mathcal O_K[S,1/(g\prod_i f_i)].
\]
The distinct powers \(d_i\) of seven exceed \(4d\), and \(d\)
is a power of seven exceeding \(3s_m\) for \(m\) slots.
The ring \(A_K\) consists of the elements of \(B_K\) with
expansion modulo \(J^4\) in \(K[T]\) of the form
\begin{equation}\label{eq:test80}
 \gamma+J^2 A+J^3 B,\qquad
 \lambda_j(A)=0,\qquad 8[1]B+4[1]A=q[T]A .
\end{equation}
Here \(\gamma\in K\), both coefficient polynomials have
degree below \(d\), and brackets extract coefficients.
For \(L=k+4\sum_i n_i T^{s_i}\) we have
\(\lambda_j(L^2)=k^2 Q_j(\mathbf n/k)\) by reading the
distinct base-four digits. We use the integral quotient,
normality of \(B_K\), and irreducibility of \(g,f_i\) proved
in Section~436 of~\cite{Full56}. The shift by one in the
enumeration only changes the list of quadratic equations.

Here are the ring details needed for a direct reading.
The polynomial \(g\) is Eisenstein at five in \(T\), and
the reciprocal of each \(f_i\) is Eisenstein at two.
Their degrees are powers of seven and the irreducible
degrees cannot drop over an extension of degree prime to
seven, by the tower law applied to a root. The polynomials
are primitive over \(\mathcal O_K\) in \(S\), as is their
product \(F\). Multiplicativity of content at every finite
prime gives \(B_K\cap K=\mathcal O_K\). The localisation
\(B_K\) is normal. Moreover
\[
 B_K/J^4B_K=\mathcal O_K[1/(2q)][T]/(J^4).
\]
Indeed \(g=2+J\) is invertible and \(J\) nilpotent there,
and the constant coefficient \(81\) of \(J^4\) is prime
to \(q\), with every other coefficient divisible by \(q\).
This proves invertibility of two and \(q\), and the
converse map exists since all the \(f_i\) are units modulo \(J\).

The positive-order parts in the linear test multiply to
zero modulo \(J^4\), proving closure under products.
The ring contains \(J^4B_K\) and has the same fraction field.
Its image contains the entire constant ring of the quotient.
Thus \(1,T,\ldots,T^{4d-1}\) span \(B_K\) over \(A_K\).
For effective finite generation express their products
and the algebra generators of \(B_K\) in this span by
division and lifting. The finitely many coefficients
generate an algebra over which the same list spans \(B_K\).
Adjoin the products of \(J^4\) with the list and lifts of
generators of the allowed quotient algebra. The latter are
obtained by clearing denominators in the linear test and
computing an integral kernel basis, which remains a generating
set after scalar extension by flatness over \(\Z\).
These elements generate \(A_K\), as required.

Given \(D=W_i\), put \(w=1+(i+e)^2+i,\ c=qw\).
Use the following coordinates and parametrisation:
\begin{equation}\label{eq:rule80}
\begin{aligned}
 X&=128+qx,&Y&=384+qy,&V_j&=qv_j,\\
 X&=\frac{t^2(1+ct)}U,&
 Y&=\frac{t^3}U+\sum_{j=1}^h c^{j-1}V_jt^j,&t&=U-2 .
\end{aligned}
\end{equation}
The parameters are \(U\ne0\) and \(V_1,\ldots,V_h\).
An absent term involving \(V_2\) is read as zero.
Define
\begin{equation}\label{eq:elim80}
\begin{aligned}
 f&=t^2(1+ct)-XU,\\
 G&=t^3-UY+V_1Ut+V_2\bigl(XU+(2c-1)t^2\bigr),\\
 H&=\operatorname{Res}_U(G,f).
\end{aligned}
\end{equation}
The last line includes the affine substitutions in
\eqref{eq:rule80}. The identity
\(cUt^2=f+XU+(2c-1)t^2\) makes \(G\) monic of degree
three without changing the common roots.

\begin{lemma}\label{lem:recover80}
The map in \eqref{eq:rule80} is the normalisation of the
geometrically integral hypersurface \(H=0\). At any point
with shifted coordinates \(x,y,v_j\in B_K\) there is a
unique parameter \(U\) over \(K(S)\), and
\[
             U,\ 8/U\in B_K,\qquad U\equiv5\bmod qB_K .
\]
The normalisation is an isomorphism in a neighbourhood of
that point on the hypersurface over \(K(S)\).
\end{lemma}

\begin{proof}
Work first over an algebraic closure of \(\Q\).
The constant term of \(f\) in \(U\) is \(4(1-2c)\ne0\).
Thus every resultant zero is in the parametrised image.
For generic \(X\), the three roots of \(f\) are distinct,
as the rational function giving \(X\) has degree three
in characteristic zero. They give distinct affine functions
of \(V\) for \(Y\), since the coefficients of \(V_1\) differ.
The product formula for the resultant gives their three
linear factors in \(Y\) up to a nonzero scalar independent
of \(X,V\), since both the leading and constant coefficients
of \(f\) are fixed. This proves reducedness, and irreducibility
follows from the parametrisation. It also proves birationality.
The element \(U\) is integral by \(G\). Adding \(V_2 f\) to
\(G\) gives a polynomial with constant term \(-8\) in \(U\),
so that \(8/U\) is polynomial in \(U\) and the coordinates.
The source is therefore finite and normal.

Now take multiplication by \(f\) on the free module with
basis \(1,U,U^2\) modulo \(G\). Its determinant is \(H\).
At a solution reduce the matrix modulo \(q\). The reduced
polynomials are defined over \(\mathbb F_q\), and are
\[
              \bar f=t^2-(9/5)U,\qquad
              \bar G=t^3-(27/5)U .
\]
Their gcd is \(U-5\), since \(\bar G-t\bar f=(9/5)U(t-3)\)
and \(U=0\) is excluded. Some two-rowed minor is thus a
unit modulo \(q\), including over the possibly nonreduced
coefficient ring. The rank over \(K(S)\) is two. More
generally on the open set of the hypersurface where that
minor is invertible, the cokernel is locally free of rank
one. It is the algebra modulo \(G,f\), so its identity
generates it by reduction at each residue field. This
identifies the normalisation with that open set there.
The root in \(K(S)\) belongs to \(B_K\) by normality and
monicity. The preceding identity gives \(8/U\in B_K\),
and a B\'ezout identity for the reduced gcd gives the
asserted congruence.
\end{proof}

\subsection{The two implications}

For a solution over \(A_K\), factor in \(K[S]\) to obtain
\[
 U=Cg^k\prod_i f_i^{n_i},\qquad
 C,\ 8/C\in\mathcal O_K,\qquad C5^k\equiv5\bmod q\mathcal O_K .
\]
Indeed \(g,f_i\) are units of \(B_K\), whose
constants are exactly \(\mathcal O_K\). Take norms in the
congruence. The norm of \(C\) is a signed power of two.
Since \(2^{90}=1\) and \(5^{90}=427\) of order seven
in \(\mathbb F_q^\times\), we obtain \(7\mid(k-1)[K:\Q]\),
so \(k\equiv1\bmod7\).

Write \(u=C2^k\). Modulo \(J^2\) one has
\(U=u(1+JL/2)\), with \(L\ne0\) since \(k\ne0\).
The vanishing of the first-order term of \(X\) forces
\[
       (u-2)\bigl(2cu^2+(1-2c)u+2-4c\bigr)=0
\]
by differentiating \eqref{eq:rule80}. The second factor
cannot vanish. At any prime over \(q\) it would give
\(u\equiv-2\), whereas \(u\equiv5(2/5)^k\).
These residues belong to the prime field, where \(2,5\)
are squares and \(-2\) is not. This comparison is made
in the prime field even when the residue degree is even.
Consequently \(u=2,\ C=2^{1-k}\) and \(-2\le k\le1\).
Hence \(k=1,\ C=1\). A constant tuple would recover a
constant \(U\) from the gcd, contradicting \(k=1\).

We now have \(t=JL+J^2M\bmod J^3\), where \([1]M=0\)
and \(\deg M\le2s_m\), by expanding the product with
\(k=1\). In \eqref{eq:test80} the coefficients of \(X\)
are
\[
 A=L^2/2,\qquad B=LM+(c/2-1/4)L^3 .
\]
There is no reduction of their coefficients since \(3s_m<d\).
Thus \([1]A=1/2,\ [T]A=4n_1,\ [1]B=c/2-1/4\).
The test gives exactly \(Q_j(\mathbf n)=0\) and \(n_1=w\).
In particular \(e\in D\).

Conversely choose any such integer vector, and take
\(U=g\prod_i f_i^{n_i}\). Choose \(b\in\Z\) with
\(81b\equiv1\bmod q\), and put
\[
                V_1=X(bJ^4-1),\qquad V_2=0 .
\]
Since \(J\equiv3\bmod q\), these coordinates are zero
modulo \(q\). We have \(U\equiv5\bmod q\), so \(X,Y\)
reduce to \(128,384\), respectively. This puts all
shifted coordinates in \(B_\Q\). The calculation for \(X\)
puts \(x\) in \(A_\Q\). The \(V_j\) pass the linear test
and \(Y\equiv t^3/U-Xt=-ct^4/U\equiv0\bmod J^4\).
Thus \(y,v_j\in A_\Q\) as well. The \(V_j\) may be changed
independently by any elements of \(qJ^4 B_\Q\). This gives
a dense subset of each such affine fibre. The free exponent
gives infinitely many different \(U\) by factorisation,
proving density in the full hypersurface. Taking \(U=g\)
and all \(V_j=0\) gives a \(B_\Q\)-point at every input.

\subsection{Degree and additive actions}

We give the degree calculation in a form that will also
give a converse. Work over a characteristic-zero field.
Consider the closure \(Z\) of a family in \(a\) coordinates
\((X,Y_1,\dots,Y_{a-1})\), given by
\begin{equation}\label{eq:inc80}
       X=P(U)/Q(U),\qquad
       \sum_{\ell=1}^{a-1} A_\ell(U)Y_\ell=B_0(U)/Q(U)
                     \qquad(U\ne0).
\end{equation}
Here \(P,Q\) are coprime, \(Q=U^s\), \(s>0\),
\(D_0=\deg P>s\), and \(A_\ell,B_0\) are polynomials
with \(\gcd_\ell A_\ell=1\). Assume the projection forgetting
\(U\) is birational. The incidence variety is smooth and
integral, since over each open set with \(A_\ell\ne0\)
it is a trivial affine bundle. It is finite over its image
since \(P-XQ\) has constant nonzero leading and constant
coefficients. In particular it is the normalisation of \(Z\).

\begin{lemma}\label{lem:line80}
For \(m_0=\max_\ell\deg A_\ell\) we have
\[
                 \deg Z=\max\{D_0+m_0,\deg B_0\}.
\]
If there is no nonzero translation direction in the
\(Y\)-coordinates then \(m_0\ge a-2\).
\end{lemma}
\begin{proof}
Intersect with a general line \(Y_\ell=b_\ell X+d_\ell\).
The parameter satisfies
\[
          \sum_\ell (b_\ell P+d_\ell Q)A_\ell-B_0=0 .
\]
Its degree is the indicated maximum and its constant term
is nonzero for general coefficients. The polynomial is
primitive as a linear polynomial in the independent \(b,d\)
over the polynomial ring in \(U\), by the two gcd conditions.
It is therefore irreducible, and as a polynomial of positive
degree in \(U\) over the rational function field in \(b,d\)
it is separable. A general line misses the complement of
the isomorphism locus in \(Z\), which has dimension at most
\(a-2\). Each root gives exactly one intersection point,
and the intersection is reduced by the displayed elimination.
Finally a constant linear dependence of the \(A_\ell\)
gives a translation direction. Independence requires
\(m_0+1\ge a-1\).
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:ruled80}]
In \eqref{eq:rule80} the coefficient list is
\(1,-t\) or \(1,-t,-ct^2\), the numerator of the right
side is \(t^3\), and \(D_0=3\). Lemma~\ref{lem:line80}
gives the asserted degrees. The coordinate shifts do not
affect these conclusions.

An additive action lifts to the normalisation. Indeed the
source obtained by multiplying the normalisation by the
affine group line is normal and the action map is dominant.
The universal property of normalisation gives the lift, and
uniqueness gives the action identities. The lift fixes \(U\),
since its pullback is a unit of a polynomial ring in the
action parameter, hence independent of that parameter.

Work over an algebraic closure of the generic \(X\)-field
and fix one of the three values \(U\). For either other
value \(U'\) write \(t'=U'-2\). The locus on the chosen
sheet whose image also belongs to the \(U'\)-sheet is
\[
 V_1+c(t+t')V_2=-\frac{t^3/U-t'^3/U'}{t-t'}.
\]
It is preserved individually, since both parameter values
are fixed and the action descends. Its linear defining
polynomial is therefore fixed. Indeed the action gives an
automorphism over the polynomial ring in the group parameter,
so the generator of the preserved prime ideal is multiplied
by a constant unit, equal to one by the identity element.
For \(h=1\) this fixes \(V_1\). For \(h=2\) the two linear
parts are independent and fix both coordinates. The action
is trivial on a dense open set and hence everywhere.
\end{proof}

\begin{example}\label{ex:rule80}
At \(w=1,\ U=5,\ V_1=V_2=0\) we get
\(X=17046/5,\ Y=27/5\) and \(x=26/5,\ y=-3/5\).
These rational values illustrate the congruence and do not
supply an integral point. With \(V_1=-X,\ V_2=0\) the
identity \(Y=-ct^4/U\) holds exactly. The factor \(bJ^4-1\)
keeps this cancellation modulo \(J^4\) while enforcing the
other congruence.
\end{example}

\subsection{A lower bound for the same class of equations}

\begin{theorem}\label{th:bound80}
Let \(a\ge3\), and take the ring \(A_K\) of
Theorem~\ref{th:ruled80}. Consider \eqref{eq:inc80}
over \(K\), with the assumptions there and no translation
direction in the \(Y\)-coordinates. If \(Z(A_K)\ne\varnothing\)
and \(Z(\mathcal O_K)=\varnothing\), then
\[
                            \deg Z\ge a+1 .
\]
The assertion includes points on the singular locus.
\end{theorem}

\begin{proof}
Suppose \(\deg Z\le a\). By Lemma~\ref{lem:line80} the
only possibility is \(D_0=2,\ s=1,\ m_0=a-2\), so the
\(A_\ell\) form a basis of all polynomials of degree at most
\(a-2\). Write
\[
         P=\alpha U^2+\beta U+\gamma,\quad \alpha\gamma\ne0,
          \qquad E_X=\alpha U^2+(\beta-X)U+\gamma.
\]
Fix a tuple over \(A_K\). At \(S=0\) it specialises to
a tuple over \(\mathcal O_K[1/5]\). At \(J=0\) its entries
are constants in \(\mathcal O_K[1/(2q)]\) by the integral
quotient of Section~436 of~\cite{Full56}. Both specialisations
preserve every polynomial identity over \(K\) of the tuple,
since \(g,f_i\) are invertible at both and constants embed
in \(K[T]/(J)\).

First suppose \(E_X\) divides
\(U\sum A_\ell Y_\ell-B_0\) in \(K(S)[U]\).
This includes the case when the two common roots are conjugate
and no lift is defined over \(K(S)\). The divisibility locus
in the original coordinates is polynomially isomorphic over
\(K\) to an affine space. Indeed use the basis change
\(\sum A_\ell Y_\ell=\sum_{i=0}^{a-2} z_i U^i\).
Modulo \(E_X\) replace \(1/U\) by
\((X-\beta-\alpha U)/\gamma\). Equating constant and linear
coefficients determines \(z_0,z_1\) polynomially in
\(X,z_2,\ldots,z_{a-2}\), since reduction uses only constant
denominators. The locus is contained in \(Z\), since \(E_X\)
has a nonzero geometric root. Both specialisations lie on it.

Take the finite set of primes dividing the denominators of
the resulting polynomial parametrisation. At each such prime
choose the parameters of a specialisation with integral output,
possible since \(5\) and \(2q\) are coprime. Approximate these
parameters sufficiently closely to keep the outputs integral
and take parameters integral outside this set. This is the
Chinese remainder theorem for fractional ideals, applied
coordinatewise after allowing the finitely many required local
pole orders. The output is integral everywhere, a contradiction.

Otherwise the two polynomials have just a linear gcd over
\(K(S)\) because the tuple lies on \(Z\). We obtain a
lift with \(U\in K(S)\). Both \(U\) and \(1/U\) are integral
over \(K[S,1/F]\) by \(E_X\), hence
\[
             U=Cg^k\prod_i f_i^{n_i},\qquad C\in K^\times .
\]
If \(k=0\), both specialisations have \(U=C\). They lie on
the same affine linear fibre in \eqref{eq:inc80}. Choose
\(M_0\) clearing their respective denominators by \(5^{M_0}\)
and \((2q)^{M_0}\). A B\'ezout combination of these two powers
equal to one gives weights for an affine combination of the
tuples that is integral, again a contradiction.

Finally take \(k\ne0\), put \(u=C2^k\), and expand
\[
 U=u(1+JL/2+J^2 M)\pmod {J^3},\qquad
               [1]M=k(k-1)/8,\quad \deg M\le2s_m .
\]
Only the binomial expansion of \(g^k\) contributes to
the constant coefficient of \(M\). Since \(L\ne0\),
the zero first-order term of \(X\) forces
\(\gamma=\alpha u^2\). Expanding \(X=\alpha U+\beta+\gamma/U\)
gives in \eqref{eq:test80}
\[
 A=\alpha u L^2/4,\qquad
 B=\alpha u(LM-L^3/8),\qquad [1]B=-\alpha u k^2/8.
\]
Thus \(8[1]B+4[1]A=0\) forces \(2q\alpha u k n_1=0\).
But the other tests give \(Q_j(\mathbf n/k)=0\) for every
\(j\), requiring \(n_1/k\ge1\) in \(\Q\). This contradiction
proves the theorem.
\end{proof}

The lower bound uses both poles of \(P/Q\), birationality,
and the affine linear relation in the remaining coordinates.
It gives no lower bound for all rational hypersurfaces.
The script \path{checks/check_ruled80.py} tests the
elimination, congruences, expansions and the quadratic
divisibility calculation on explicit instances.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}